\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[hmargin=26mm,vmargin=23mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{154861}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\usepackage{bookmark}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}

\newcommand{\diam}{\operatorname{diam}}

\newcommand{\dd}{\mathcal D}

\newcommand{\ceil}[1]{\lceil#1\rceil}
\numberwithin{equation}{section}
\newcommand{\calD}{\mathscr D}
\newcommand{\calL}{\mathcal L}

\newcommand{\hd}{\dim_{\rm H}}
\newcommand{\pd}{\dim_{\rm P}}

\newcommand{\addr}{\mathcal N}
\newcommand{\hole}{\mathcal E}

\newcommand{\sA}{s_A}
\newcommand{\lcoeff}{\operatorname{lc}}
\hypersetup{pdftitle={Infinite coding fibres for a varying common contraction}}
\title{\vspace{-8mm}Infinite coding fibres for a varying\\ common contraction}
\author{\normalsize Sponsored by \textbf{Axel Hu}\\[2pt]
\small Research, writing and Lean formalization by OpenAI Codex}
\date{}
\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research and writing)}}
\begin{document}
\maketitle

\begin{abstract}
For almost every $x$ between $1/4$ and $1/3$, the number of
representations of a real number as $\sum_{j\ge 0} w_j x^j$ with
$w_j\in\{0,1,3\}$ is bounded by a constant depending only on $x$.
This gives a negative answer to Question~5.3 of Simon and Xiao.
On every closed interval $[a,b]$ in this range, $a<b$, the parameters
admitting an infinite fibre have Hausdorff and packing dimensions
$\log 3/\log(1/b)$. The same formula holds for the joint set of
parameters and values. We obtain a local formula for arbitrary
alphabets with at most four digits, including the images of the joint set under all nonzero linear functionals. For larger alphabets we give a bound in terms of
rectangles and exhibit a five-digit obstruction. The main estimate
counts tuples near planes. Leading coefficients of three-term minors
force many distinct relative delays between two common input words.
Each delay uses a disjoint part of a single table of conditional
mutual informations. We transfer the resulting estimate to the
contraction scale using a theorem of Corso and Shmerkin.
\end{abstract}

\section{Fibre size and local dimension}\label{s:main}

Let $A$ be a set of $\ell\ge2$ distinct real digits. For $0<x<1$
write
\[
 \pi_x(w)=\sum_{j=0}^\infty w_j x^j,\qquad
 K_x=\pi_x(A^{\N_0}),\qquad
 \addr(x,y)=\#\{w:\pi_x(w)=y\},
\]
where $\N_0=\{0,1,\ldots\}$. Thus $K_x$ is the attractor of the
maps $z\mapsto xz+d$, $d\in A$. We work on the open interval
$I_A=(0,1/\ell)$. Set
\[
 h=\log\ell,\qquad \chi(x)=\log(1/x),\qquad
 \sA(x)=h/\chi(x).
\]
All logarithms are natural. For $M=1,2,\ldots,\infty$ let
\[
 Z_M=\{(x,y)\in I_A\times\R:\addr(x,y)\ge M\},\qquad
 T_M=\{x:(x,y)\in Z_M\text{ for some }y\}.
\]
Here $\addr\ge\infty$ means that there are infinitely many distinct
addresses. Also let $T_{\rm u}=\bigcap_{M<\infty}T_M$.
This last set allows the point $y$ to change with $M$.

\begin{thm}\label{t:sx}
For $A=\{0,1,3\}$ and $1/4<a<b<1/3$, each of
\[
 T_\infty\cap[a,b],\quad T_{\rm u}\cap[a,b],\quad
 Z_\infty\cap([a,b]\times\R)
\]
has Hausdorff and packing dimensions equal to $\log 3/\chi(b)$.
This also holds for the image of the third set under any nonzero
linear functional. Consequently for Lebesgue almost every
$x\in(1/4,1/3)$ there is a finite $M_x$ such that
$\addr(x,y)\le M_x$ for all $y\in\R$.
\end{thm}

Simon and Xiao \cite[Question~5.3]{SX} ask whether $T_\infty$ in
this example has positive Lebesgue measure. Their
Theorem~1.7 gives density and the local Hausdorff lower bound in
terms of the dimension of the attractor. To see transversality here,
write a first-digit difference as $F(x)=\sum_{j\ge0}d_jx^j$,
choosing the sign so that $d_0\ge1$. Then
$xF'(x)\le |F(x)|-1+3x^2/(1-x)^2\le |F(x)|-1/4$,
so $|F(x)|<1/8$ implies $|F'(x)|>3/8$. In particular the
exceptional parameters have Hausdorff dimension one on the whole
open interval, which is consistent with Theorem~\ref{t:sx}.
The upper bound requires control of large multiplicities even when
the addresses that witness them have long common prefixes. We obtain
it with a finite threshold on the number of addresses. The argument
also bounds the dimension before projecting the pairs $(x,y)$.

Define the rectangle capacity of an alphabet by
\begin{equation}\label{e:cap}
 K=K(A)=\max\big\{|E||F|:\ \varnothing\ne E,F\subset A,\quad
      uE+vF+w\subset A,\quad u,v,w\in\R,\ uv\ne0\big\}.
\end{equation}
The sum denotes all combinations. We always have $K\ge\ell$.
If every nonzero ordered difference in $A-A$ occurs just once,
then $K=\ell$. Indeed, changing the $E$-coordinate at two
different $F$-coordinates gives the same nonzero difference twice.

\begin{thm}\label{t:finite}
Let $0<a<b<1/\ell$. Given $\eps>0$ there exists a finite $M$
such that
\begin{equation}\label{e:finite}
 \pd\big(Z_M\cap([a,b]\times\R)\big)
       \le\frac{\log K+\eps}{\chi(b)} .
\end{equation}
In particular the bound without $\eps$ holds for $Z_\infty$ on
the same strip and for $T_{\rm u}\cap[a,b]$. The proof allows
multiple roots of differences of address functions.
\end{thm}

To localize the lower bound, let $\calD=T_2$ be the set where
strong separation fails. Let $\calD'$ be its set of accumulation
points relative to $I_A$. Put
\[
 \Gamma=\{(x,y):x\in\calD',\ y\in K_x\}, \qquad
 s(U)=\sup_{(x,y)\in U\cap\Gamma}\sA(x)
\]
for open $U\subset I_A\times\R$, with empty supremum equal to
zero. We use relative closures in this strip.

\begin{thm}\label{t:local}
For every alphabet, $Z_3\subset\Gamma=\overline{Z_\infty}$.
For any open $U$ as above and $G:U\to\R$ of class $C^1$ with
$\nabla G\ne0$ on $U\cap\Gamma$,
\begin{equation}\label{e:low}
             \hd G(Z_\infty\cap U)\ge s(U).
\end{equation}
If $K=\ell$, or if $\ell\le4$, then
\[
 \hd G(Z_\infty\cap U)=\pd G(Z_\infty\cap U)
 =\hd(Z_\infty\cap U)=\pd(Z_\infty\cap U)=s(U).
\]
For every open $J\subset I_A$ in these cases,
$\hd(T_\infty\cap J)=\pd(T_{\rm u}\cap J)
=\sup_{x\in\calD'\cap J}\sA(x)$.
\end{thm}

In Section~\ref{s:five} we give a five-digit alphabet for which
the local dimension of the joint set exceeds the formula with
$\log\ell$, and the bound with $\log K$ is sharp in the local
limit. This example concerns the joint set.

\subsection*{How the estimates fit together}

For most parameters in a sense made precise below, a single row
of $n$ digits can be distinguished at some exponential resolution
along a sequence of lengths. Consider many rows constrained to a
thin neighbourhood of a translate of a fixed plane. If any two
rows determine the others, the immediate cost is $2nh$ in log
cardinality. For $K=\ell$ we reduce this to $n(h+\eps)$. The
plane can have arbitrary real slopes subject to a pairwise
independence condition.

The additional information comes from testing differences of
tuples in the tube. After pinning a different pair of tuples in
each row, a lowest-order calculation forces a list of distinct
delays. All tests in the list constrain the same two words.
Revealing the words in different orders counts their full joint
entropy many times, whereas the sum of all conditional dependence
terms stays bounded by their original entropy. Sections~\ref{s:tests}
through~\ref{s:delays} establish this part at fine resolution.
Section~\ref{s:lift} uses \cite[Proposition~3.8]{CS} to transfer
the result to lengths comparable to $x^n$. The transfer requires
an estimate for tubes about higher dimensional planes as well.
In Section~\ref{s:jets} a common derivative of the address
functions supplies the plane at each node of a tree of actual
witnesses. Section~\ref{s:low} treats the lower bound, including
how to approach multiple roots and how to keep a prescribed
observable nondegenerate.

For packing dimension we use its standard characterization as the
infimum over countable covers of the supremum of the upper box
dimensions of the covering sets \cite[Chapter~3]{Falconer}.
In particular all upper bounds on countable pieces below are
upper box bounds on bounded sets. Multiplicative constants may
depend on fixed data but are uniform in the length in question.

\section{One sequence of lengths for all leading terms}\label{s:tests}

Fix $[a,b]\subset I_A$. For finite words we put
$\pi_x(w)=\sum_{j=0}^{n-1}w_jx^j$ if $|w|=n$. A word difference
is the corresponding polynomial with coefficients in $A-A$. For
a nonzero polynomial $f$ let $\nu(f)$ be its order at zero and
$\lcoeff(f)$ its coefficient at that order.

Consider either a single word difference, or a sum of at most three
signed products of three word differences each, all of length $n$.
Ignore identically zero products. Each remaining product has a
first possible degree, the sum of the orders of its factors. Call
the expression \emph{detected} if there is at least one remaining
term and the signed leading coefficients of the terms with
smallest such degree have nonzero sum. Thus no conclusion is
requested when the first possible coefficient cancels.

\begin{lem}\label{l:generic}
There exists $\hole\subset[a,b]$ with $\pd\hole=0$ such that for
each $x\in[a,b]\setminus\hole$ there are $0<\gamma<1$ and an
unbounded set of positive integers $\calL_x$ with the following
property. At every $n\in\calL_x$ each detected expression has
absolute value greater than $\gamma^n$ at $x$. In particular all
distinct length $n$ words have values separated by more than
$\gamma^n$.
\end{lem}

\begin{proof}
Choose $2b<\rho<1$. For a polynomial $f=\sum a_j z^j$ write
$\|f\|_\rho=\sum |a_j|\rho^j$. Dividing a detected expression by
the power $z^s$ of its smallest possible degree gives a polynomial
$f$ satisfying
\[
 s\le 3n,\qquad |f(0)|\ge c>0,\qquad \|f\|_\rho\le M
\]
with $c,M$ depending only on $A,\rho$. The first possible
coefficient belongs to a fixed finite set. For the upper bound,
remove the initial powers from each nonzero factor separately.
Each remaining factor has norm at most $\diam A/(1-\rho)$,
and the extra powers of $z$ have norm at most one.

Here is a direct small-value estimate. For $|y|\le b$, write
$f(z)=f(y)+(z-y)g(z)$. Expanding on monomials gives
\[
 |f(y)|+(\rho-|y|)\|g\|_\rho\le \|f\|_\rho .
\]
Suppose that at $J$ points of $[a,b]$ separated by at least $1/Q$,
$Q\ge1$, we have $|f|\le\tau$. Choosing one of the points as $y$
gives $|g|\le 2Q\tau$ at the other points. By induction from
$J=0$, evaluation at zero yields
\begin{equation}\label{e:newton}
 |f(0)|\le (3Q)^J\tau+
             \left(\frac{b}{\rho-b}\right)^J\|f\|_\rho .
\end{equation}
Indeed the two contributions to the first term in the induction
step are $\tau$ and at most $b(3Q)^{J-1}2Q\tau$.

Take $J$ large enough that the last term in \eqref{e:newton}
is less than $c/2$. The set where the original expression has
absolute value at most
\[
                   a^{3n}(c/2)(3Q)^{-J}
\]
can be covered by at most $J$ intervals of length $2/Q$.
There are at most $C_0^n$ expressions for a fixed $C_0$. For
any $R>1$ let $Q=R^n$ and choose $\gamma=\gamma_R>0$ sufficiently
small that $\gamma^n$ is at most the displayed threshold for every
$n\ge1$. The set of parameters at which some detected expression
fails the test at \emph{every} $n\ge N$ has upper box dimension
at most $\log C_0/\log R$, by the covers just obtained at all
those lengths. Take the union over $N$, then the intersection
over integer $R\ge2$. This proves the assertion.
\end{proof}

We shall apply only the three products in a determinant with two
prescribed zero entries in different rows and columns. If we
specify lower bounds on the orders of the factors, the same test
forces cancellation at the resulting common degree whenever the
three sums of lower bounds are equal and the absolute value is at
most $\gamma^n$. In fact, a nonzero sum there would make the
expression detected. This formulation allows zero factors and
indices outside the original word.

\section{Two inputs and many relative delays}\label{s:entropy}

We first give a purely finite estimate. We use Shannon entropy
$H$ and mutual information $I$ for finite random variables. A
conditional entropy or mutual information with random conditioning
data is the average of the corresponding quantities on its atoms.

\begin{lem}\label{l:rect}
Let $(Y,Z)$ take values in $A^2$. Suppose that all rectangles
$E\times F$ in its support have cardinality at most $K$, where
$K\ge1$. For $0<r<1$ one has
\begin{equation}\label{e:rect}
 H(Y,Z)\le \log K+2r\ell^2+C_r I(Y;Z),\qquad
 C_r=1+\ell^2/r^4 .
\end{equation}
\end{lem}

\begin{proof}
Write $p$ for the joint distribution and $q$ for the product of
its marginals. On summing $p\log(p/q)\ge p-q$ over the support
of $p$ we get $I(Y;Z)\ge q\{p=0\}$. If $I(Y;Z)\ge r^4$ the claim
follows from $H(Y,Z)\le2\log\ell$. Otherwise all pairs of letters
with both marginal probabilities greater than $r^2$ occur.
They form a rectangle of size at most $K$. For each positive
probability $p_i$ put
\[
      u_i=p_i\log(1/p_i)-p_i\log K+p_i .
\]
We have $u_i\le1/K$. Outside the rectangle $p_i\le r^2$,
so $p_i\log(1/p_i)\le2p_i\log(r/p_i)\le 2r-2p_i$ and
$u_i\le2r$. Summing gives the result.
\end{proof}

Translate $A$ if necessary so that $0\in A$. We pad all words by
zero on both sides and use integer time. Below $Y_{<i}$ means
the full prefix strictly before $i$, with the padding understood.

\begin{prop}\label{p:delays}
Let $S$ be a finite nonempty set whose elements are distinguished
by a pair of words $(Y,Z)$ of length $n$ in $A$. Suppose that for
each of $L$ tests we have an output word $X$ of the same length
and alphabet, integers $u,v$ and nonzero real coefficients $\alpha,\beta$.
For each test and every $t\in\Z$, suppose
\begin{equation}\label{e:rule}
 X_t=\alpha Y_{t-u}+\beta Z_{t-v}
          +g_t(Y_{<t-u},Z_{<t-v})
\end{equation}
on $S$, for some functions $g_t$. If the $L$ differences $u-v$
are distinct, then for $K=K(A)$ and $0<r<1$,
\begin{equation}\label{e:entropy}
 (L-C_r)\log |S|\le L n(\log K+2r\ell^2).
\end{equation}
\end{prop}

\begin{proof}
Use the uniform distribution on $S$. For fixed prefixes in
\eqref{e:rule}, any rectangle in the conditional support of the
two current letters gives one of the affine configurations in
\eqref{e:cap}. Apply Lemma~\ref{l:rect} for $0\le t<n$. For all
other $t$ the output is constant. Conditionally on the prefixes,
each current letter then determines the other, so the joint
entropy is exactly the mutual information.

For one test we sum over $t$ in increasing order. Only finitely
many terms are nonzero. The left side of \eqref{e:rect} with
conditioning sums to $H(Y,Z)=\log|S|$, by the chain rule. The
dependence terms are taken from the nonnegative array
\[
       J(i,j)=I(Y_i;Z_j\mid Y_{<i},Z_{<j}).
\]
For that test the positions are $(i,j)=(t-u,t-v)$. Distinct
differences give disjoint diagonals. Applying the chain rule
first in one index and then the other gives
\[
        \sum_{i,j\in\Z} J(i,j)=I(Y;Z)\le H(Y,Z).
\]
After summing all tests, the constant term was charged at only
$n$ positions per test. This proves \eqref{e:entropy}.
\end{proof}

For any $\eps>0$, first choosing $r$ small and then $L$ large,
Proposition~\ref{p:delays} gives $\log|S|\le n(\log K+\eps)$.
Neither choice depends on $n$ or on the numerical values of the
slopes. The use of the equation outside the time interval matters
when the two inputs are badly misaligned.

\section{Extracting delays from a tube}\label{s:delays}

A length $n$ tuple in $m$ rows consists of one word in $A^n$ in
each row. Its value in $\R^m$ is obtained by applying $\pi_x$ in
every row. All counts are of tuples, retaining multiplicity of
values. Use Euclidean distance for tubes.

\begin{prop}\label{p:fine}
Fix $\eps>0$ and an integer $k_*\ge2$. There is
$m_0=m_0(A,k_*,\eps)$ with the following property. Take any
$x\in[a,b]\setminus\hole$ as in Lemma~\ref{l:generic}. There is
an integer $d\ge1$ depending only on $x$ and its test threshold,
such that for $m\ge m_0$ and $2\le k\le k_*$ the following holds.
Let $V\subset\R^m$ be a fixed $k$-dimensional linear space on
which the coordinate forms are pairwise linearly independent.
For any fixed $D>0$, at all sufficiently large $n\in\calL_x$,
every tube of radius $D x^{dn}$ about a translate of $V$ contains
at most
\begin{equation}\label{e:fine}
             \exp\{n((k-2)h+\log K+\eps)\}
\end{equation}
length $n$ tuples. The starting length may depend on $V,D$ and
$x$. For any dimension $k$ and any $V$, without a condition on
the coordinate forms, one always has the coarser bound
$\exp(nkh)$ at the same precision, for sufficiently large
$n\in\calL_x$.
\end{prop}

\begin{proof}
Choose $d$ so that $x^d<\gamma$ in Lemma~\ref{l:generic}. Fix
the direction space. Choose $k$ pivot rows whose restrictions to
$V$ form a basis of the dual space. Each other row is an affine
function of the pivot values up to $O_{V,D}(x^{dn})$, uniformly
over translates. Thus the $k$ pivot words determine the tuple
by the single-difference test, proving the coarse bound.

\subsection*{Reduction to two free coordinates}
Represent the $m$ forms by their coefficient vectors in this
basis. Among at least $m/k$ forms one can normalize the same
coordinate to one. The normalized vectors are distinct. Given
an integer $H_0$, if $m>kH_0^k$, some other coordinate assumes
more than $H_0$ values on these vectors. Retain one row for
each such value and call the set of retained indices $T$.
Fix the words in the remaining $k-2$ pivot coordinates, at cost
at most $\exp(n(k-2)h)$. On each resulting family $S$, the
retained forms restricted to the two free coordinates are
pairwise independent.

Write $W_i$ for the word in row $i$. For any two tuples in $S$
write $\Delta_i$ for the word difference in row $i$. For
distinct $b_1,c\in T$ and any $i$, there are constants $a_i,b_i$
depending on the forms such that for every pair of tuples
\begin{equation}\label{e:linear}
       \Delta_i(x)=a_i\Delta_c(x)+b_i\Delta_{b_1}(x)
                          +O_{V,D}(x^{dn}).
\end{equation}
Indeed the coefficients solve a nonsingular two-by-two system,
and the fixed pivot words cancel upon subtraction. It follows
that \emph{any} two retained words distinguish all tuples in $S$.
We may assume $|S|>\ell^n$.

\subsection*{Reference columns}
For each $j\in T$ choose two distinct tuples with the same
$j$-word and write their difference column as $(d_i^j)_i$.
Thus $d_j^j=0$ and $d_i^j\ne0$ for $i\in T\setminus\{j\}$.
Put
\[
       o_{ij}=\nu(d_i^j),\qquad p_{ij}=\lcoeff(d_i^j)
                    \quad (i,j\in T,\ i\ne j).
\]
Fix a reference index $c\in T$. For a second index $b_1$ and
$i\in T\setminus\{b_1,c\}$, use \eqref{e:linear} on both
reference columns and on an arbitrary difference column $\Delta$.
Since the entries evaluated at $x$ are bounded, we get
\begin{equation}\label{e:det}
 \left|\left(
 \Delta_i d_c^{b_1}d_{b_1}^c
 -d_i^{b_1}\Delta_c d_{b_1}^c
 -d_i^c\Delta_{b_1} d_c^{b_1}\right)(x)\right|
                       \lesssim_{V,D,A,x}x^{dn}.
\end{equation}
In fact, replacing the three entries in row $i$ by their errors
in \eqref{e:linear} leaves this expression unchanged.
For $n$ sufficiently large in $\calL_x$, the right side is
smaller than $\gamma^n$. Thus every nontrivial first possible
coefficient in \eqref{e:det} must cancel.

Define
\[
 u_i=o_{i b_1}-o_{c b_1},\qquad v_i=o_{ic}-o_{b_1 c},
 \qquad \alpha_i=p_{i b_1}/p_{c b_1},\qquad
 \beta_i=p_{ic}/p_{b_1 c}.
\]
Use $f[j]$ for a coefficient, extended by zero outside the
word. If $\Delta_c$ vanishes before $t-u_i$ and $\Delta_{b_1}$
before $t-v_i$, then
\begin{equation}\label{e:digit}
        \Delta_i[t]=\alpha_i\Delta_c[t-u_i]
                          +\beta_i\Delta_{b_1}[t-v_i].
\end{equation}
Indeed, an earlier nonzero $\Delta_i$ would make the first term
in \eqref{e:det} alone contribute at the first possible degree.
With all three lower bounds established, compare the coefficient
at $t+o_{c b_1}+o_{b_1 c}$. This proves \eqref{e:digit}, including
the case when that coefficient is beyond one of the words.
Taking differences inside any prescribed pair of prefix classes
proves \eqref{e:rule} for $X=W_i$, $Y=W_c$ and $Z=W_{b_1}$.
The remaining issue is to select $b_1$ once so as to obtain many
different values of $u_i-v_i$.

\subsection*{A finite tree of leading coefficients}
For distinct $i,j\in T\setminus\{c\}$ write
\[
        h_{ij}=o_{ij}-o_{ic}-o_{cj},\qquad
        l_{ij}=\frac{p_{ij}}{p_{ic}p_{cj}}.
\]
There are at most $B=B(A)$ possibilities for $l_{ij}$ because
all $p$'s lie in $(A-A)\setminus\{0\}$. For $i,j\ne c$, now
allowing $i=j$, let
\[
       C_{ij}(s)=\frac{d_i^j[o_{ic}+o_{cj}+s]}{p_{ic}p_{cj}},
                             \qquad s\in\Z .
\]
On the diagonal this is identically zero. Off the diagonal it is
zero before $h_{ij}$ and takes the nonzero value $l_{ij}$ there.
For $i\ne k$ and $k\ne j$ in $T\setminus\{c\}$,
\begin{equation}\label{e:cocycle}
 s=h_{ik}\le h_{kj}\quad\Longrightarrow\quad
           C_{ij}(s)=l_{ik}+C_{kj}(s).
\end{equation}
To verify it, set $b_1=k$, $\Delta=d^j$ and
$t=o_{ic}+o_{cj}+s$ in \eqref{e:digit}. The first input is read
at $o_{cj}$, and the second at $o_{kc}+o_{cj}+s\le o_{kj}$.
This also checks both prefix hypotheses.

Taking $j=i$ in \eqref{e:cocycle} excludes $h_{ik}<h_{ki}$,
and hence $h_{ik}=h_{ki}$. Next, for three distinct indices,
\begin{equation}\label{e:rise}
  (h_{ij},l_{ij})=(h_{kj},l_{kj})
        \quad\Longrightarrow\quad h_{ik}>h_{ij}.
\end{equation}
Otherwise the two coefficients $C_{ij},C_{kj}$ would agree at
$s=h_{ik}$, contradicting $l_{ik}\ne0$.

We give the extraction argument with a length-independent bound.
Fix $L$ as required by Proposition~\ref{p:delays}. Let $N_0=0$
and $N_{e+1}=1+LB N_e$. For $0\le e\le L$ in any set of more
than $N_e$ non-reference indices there is a column seeing at
least $e$ distinct off-diagonal levels within the set. For the
induction step take a pivot $j$. If it already sees $e+1$
levels, we are done. Otherwise, among the remaining indices,
the pairs $(h_{ij},l_{ij})$ have at most $LB$ values. Choose a
class of size greater than $N_e$ with the same pair. By
\eqref{e:rise} all its internal levels are strictly larger than
the level towards $j$. Apply induction within this class, then
add $j$ using symmetry of the levels. This proves the assertion.

Take $H_0>N_L+1$ in the reduction. Choose the column $b_1$
just obtained and $L$ rows witnessing different $h_{i b_1}$.
Since $u_i-v_i=h_{i b_1}+o_{b_1 c}$, these give distinct
relative delays. Proposition~\ref{p:delays} now bounds $|S|$ by
$\exp(n(\log K+\eps))$. Restoring the frozen coordinates proves
\eqref{e:fine}. The choices of $L,B,H_0$ were independent of the
rank and of the chart. It suffices to take $m_0$ larger than
$kH_0^k$ for $2\le k\le k_*$.
\end{proof}

\section{Returning to the contraction scale}\label{s:lift}

The next result is a slicing estimate for products with identical
contractions. The thin tubes in Proposition~\ref{p:fine} cannot
simply be enlarged by a covering argument. We use high moments and
keep track of the directions in which projection loses a full
dimension.

\begin{thm}\label{t:natural}
Let $\eps>0$. For $m$ sufficiently large in terms of $A,b,\eps$,
for every $x\in[a,b]\setminus\hole$ and every two-plane
$P\subset\R^m$ with pairwise independent coordinate forms, the
maximum number of length $n$ tuples in a tube of radius $D x^n$
about a translate of $P$ is at most
\begin{equation}\label{e:natural}
                         \exp(n(\log K+\eps))
\end{equation}
for all sufficiently large $n$. Here $D>0$ is arbitrary and
fixed. For fixed $x$ the starting length can be chosen uniformly
on compact sets of these directions.
\end{thm}

\subsection{The moment comparison used below}

Let $\mu$ be the image under $\pi_x$ of the uniform product
measure on $A^{\N_0}$. For any linear subspace $V$ let $\mu_V$
be the projection of $\mu^{\otimes m}$ to $V^\perp$, and fix
orthonormal coordinates there. For a probability $\nu$ write
$S_q(\nu,j)=\sum_{Q\in\dd_j}\nu(Q)^q$, with $\dd_j$ the half-open
dyadic cubes of side $2^{-j}$. We use the dimension
\[
       D_q(\nu)=\liminf_{j\to\infty}
             \frac{-\log S_q(\nu,j)}{(q-1)j\log 2}.
\]
For the homogeneous measures here this is a limit.
For $p\ge1$ an integer set $q=p+1$ and
\[
         g_p(V)=mh-\chi(x)D_q(\mu_V).
\]
Let $j_n$ satisfy $2^{-j_n}\asymp x^n$ with bounded rounding
error, for instance $j_n=\lceil n\chi(x)/\log2\rceil$.

For a uniformly random tuple of $m$ length $n$ words, let
$N(V,n,d)$ count all tuples with projected value in the same
cube of $\dd_{d j_n}$ as this tuple, and set
$W_p(V,n,d)=\E N(V,n,d)^p$. For $d=1$ we have
\begin{equation}\label{e:moment}
             \lim_{n\to\infty}\frac{\log W_p(V,n,d)}{np}
                   =g_p(V).
\end{equation}
Indeed for the projected uniform law $\mu_{V,n}$ on partial
sums, with all coincidences given their full mass,
\[
 W_p(V,n,d)=\ell^{mnp} S_q(\mu_{V,n},d j_n).
\]
At level $j_n$ the partial sums and the infinite sums have
a coupling with displacement $O(x^n)$. Each cell can send to and
receive from a bounded number of cells, so their $q$-sums are
comparable by convexity.

We record precisely the external input. If $V^\perp$ has positive
dimension and
\begin{equation}\label{e:unsat}
 D_q(\mu_V)<D_q(\mu_{V'})+1
       \quad\text{for every } V'\supset V,\quad
                   \dim V'=\dim V+1 ,
\end{equation}
then \eqref{e:moment} holds for \emph{every fixed positive
integer} $d$. The finer grid has level $d j_n$, while the
normalization in the dimension estimate still uses $j_n$.
This is Corso--Shmerkin
\cite[Section~3.4, Proposition~3.8]{CS}. In their notation the
base space has one point, the contraction is $x$, and the
translation law is the projection of the uniform law on $A^m$.
This is a pleasant model in their Definition~1.1, and
\eqref{e:unsat} is exactly their Definition~1.7 since orthogonal
projection onto the next hyperplane amounts to enlarging the
kernel. The digit law spans the quotient affinely. In particular
the limiting measure is non-atomic in positive dimension. Indeed,
if it had atoms of maximal mass, their finite set would be taken
into itself by each inverse branch of positive weight, which
would force a common fixed point. Their hypothesis (3.46) holds
by the existence of the limit for the one-point base
\cite[Lemma~1.5 and Proposition~2.12]{CS}. Bounded changes of
$j_n$ change all these $q$-sums by bounded factors for fixed $d$.
The exponential separation used subsequently in the proof of
their Theorem~1.9 is not a hypothesis of Proposition~3.8.
We require no exponential separation of the projected digit
system. For $V=\R^m$, \eqref{e:moment} is automatic at every
resolution.

\subsection{Enlarging the kernel}

\begin{proof}[Proof of Theorem~\ref{t:natural}]
Take $0<\eta<\eps/4$. Fix an integer
\[
 k_*\ge2+\ceil{\frac{h}{\chi(b)-h}}
\]
and take $m$ at least $k_*$ and sufficiently large for
Proposition~\ref{p:fine} with margin $\eta$. Fix $x,P$ and let
$d$ be the fine exponent in that proposition. We claim, for
every positive integer $p$, that
\begin{equation}\label{e:pg}
                       g_p(P)\le\log K+\eta .
\end{equation}

Start with $V=P$. At any failure of \eqref{e:unsat} increase
the kernel dimension by one, choosing $V'$ with
$g_p(V')\ge g_p(V)+\chi(x)$. Stop at the first kernel satisfying
\eqref{e:unsat} or at the whole space. If this takes $r$ steps,
the final kernel $V$ has dimension $2+r$ and
\[
                    g_p(P)\le g_p(V)-r\chi(x).
\]
At this final kernel \eqref{e:moment} holds with the chosen $d$.
Each projected cube at level $d j_n$ lifts to a subset of a tube
of radius $O(x^{dn})$. Along $\calL_x$ the coarse bound of
Proposition~\ref{p:fine} gives $N(V,n,d)\le\ell^{(2+r)n}$,
so $g_p(P)\le2h-r(\chi(x)-h)$. If $r(\chi(x)-h)\ge h$, this
proves \eqref{e:pg}. Otherwise $2+r\le k_*$. The coordinate
forms are still pairwise independent on $V$ because they already
are on $P$. The finer estimate \eqref{e:fine} gives
\[
        g_p(P)\le rh+\log K+\eta-r\chi(x)\le\log K+\eta .
\]
The stopping kernel can depend on $p$. No exchange of limits over
that family is needed.

Choose $p$ large enough that $mh/p<\eta$. A cell at level $j_n$
containing $N$ tuples contributes $N^{p+1}/\ell^{mn}$ to
$W_p(P,n,1)$. By \eqref{e:moment} and \eqref{e:pg} we have,
for large $n$,
\[
      \frac{\log N}{n}\le
          \frac{p(\log K+2\eta)+mh}{p+1}
          \le\log K+3\eta
\]
for every nonempty cell. A tube about a translate of $P$ of
radius $D x^n$ projects into a bounded number of cells. This gives
\eqref{e:natural} with room to spare.

For uniformity, put $R_0=\sqrt m\,\max_{d\in A}|d|/(1-b)$, a
bound on the norm of every partial sum in $m$ rows. Enlarge $D$
so that $D(1-b)\ge R_0$. Let $B_n(P)$ be the
largest tuple count in a closed tube of radius $D x^n$, with
$B_0=1$. Then
\begin{equation}\label{e:subm}
                  B_{n+l}(P)\le B_n(P) B_l(P).
\end{equation}
Indeed for $l\ge1$, the distance of the prefix from the same
translate is at most $x^n(R_0+D x^l)\le D x^n$. For each fixed
prefix the rescaled suffix is in one translated $l$-tube.
For fixed $n$, $B_n$ is upper semicontinuous in the direction.
Indeed there are finitely many tuples, and the projected centres
of nonempty closed tubes stay in a bounded set. Each direction
has a length $n$ for which the required exponent holds strictly
with $\eps$ replaced by a smaller positive margin. By compactness
finitely many such neighbourhoods suffice. Repeat the one
available length for each direction by \eqref{e:subm}, absorbing
the bounded remainder into the margin. This proves uniformity.
\end{proof}

We also need the following immediate one-row consequence. For
every $x\notin\hole$ in the interval of Lemma~\ref{l:generic},
every constant $D>0$ and every $\eta>0$, all intervals of length
$D x^n$ contain at most $\exp(\eta n)$ words for large $n$. To
see this, take $m=1$ and kernel zero in \eqref{e:moment}.
If \eqref{e:unsat} holds, at fine precision the
single-difference test gives at most one word per cell for
$n\in\calL_x$ large, whence $g_p(0)=0$. If it fails, the bound
$g_p(0)\le h-\chi(x)<0$ suffices and in fact contradicts
$W_p(0,n,1)\ge1$. Now use large $p$ as above. In particular,
for any $\eta>0$ and all large $L$ one can choose at least
$\exp(L(h-\eta))$ words of length $L$ whose images of the convex
hull of $K_x$ are mutually separated by positive distances.
A greedy choice discarding a sufficiently large fixed multiple
of $x^L$ around each chosen partial sum gives this conclusion,
using margin $\eta/2$ in the count. The selected finite set of
intervals remains separated in a neighbourhood of $x$.

\section{A tree of common derivatives}\label{s:jets}

\begin{proof}[Proof of Theorem~\ref{t:finite}]
We may translate $A$ by a constant to arrange $0\in A$.
This preserves \eqref{e:cap} and changes the graph by a smooth
shear $(x,y)\mapsto(x,y+c/(1-x))$ which is bi-Lipschitz on
the strip.

\subsection*{Selection of a derivative}
Write $F_w(z)=\sum_{i\ge0}w_i z^i$. For distinct addresses,
divide their difference by $z^j$ where $j$ is the first index
of disagreement. The resulting functions form a compact family
for locally uniform convergence on the unit disc and their
constant terms are bounded away from zero. Hence there is a
finite upper bound $J\ge1$ on the multiplicities of their roots
in $[a,b]$. Otherwise a convergent subsequence of the functions
and of the roots would give a limiting function with all
derivatives zero at an interior point of the disc.

Fix $m\ge3$ sufficiently large for Theorem~\ref{t:natural} with
margin $\eps$, and take $M>(m-1)^J$. At a point of $Z_M$ choose
$M$ distinct addresses. Group these by successive derivatives at
the given parameter, starting with the common zeroth derivative.
All groups are singletons by level $J$. If each split had at
most $m-1$ children the total number of addresses would be at
most $(m-1)^J$. Thus we can choose $0\le s<J$ and $m$ addresses
that agree in all derivatives through order $s$, with pairwise
distinct derivatives of order $s+1$.

\subsection*{Countable pieces}
First restrict $x$ to $[a,b]\setminus\hole$. Group the witnesses
by $s$ and by a fixed positive lower bound $\theta$ on the
differences in order $s+1$, using $\theta$ from a sequence
decreasing to zero. All relevant derivatives up to order $J+1$
are bounded uniformly on $[a,b]$, for prefixes as well as
infinite addresses. Subdivide $[a,b]$ into sufficiently short
intervals so that each of these pairwise differences, for a
witness in the interval, has absolute value at least
$3\theta/4$ throughout the interval. We work on one such piece.

The planes spanned by $\ind=(1,\ldots,1)$ and vectors $v$ with
the above uniform size bound and $|v_i-v_j|\ge\theta/2$ for
$i\ne j$ form a compact family. All its members satisfy the
pairwise independence condition in Theorem~\ref{t:natural}.
For a fixed sufficiently large radius constant $D$, that theorem
applies at every good parameter, uniformly over this family.
Split the piece further according to an integer $L_0$ from which
the tube count holds at the given parameter for all lengths and
all planes in this family. No common starting length over the
entire good parameter set is assumed. Choose a fixed $L\ge L_0$
and only then take the initial prefix length $n$ sufficiently
large. The constant $D$ below can be chosen in terms of the
fixed interval, $m,A,J$, independently of $L$.

\subsection*{Size and offspring of a prefix}
Keep all ordered $m$-tuples of length $n$ prefixes that have a
witness on the piece. For a fixed node write $u_i(z)$ for the
$s$-th derivative of the $i$-th prefix polynomial and let
\[
     D_n(z)=(n)_s z^{n-s},\qquad
     (n)_s=n(n-1)\cdots(n-s+1),\qquad (n)_0=1.
\]
The $s$-th derivative of a tail beginning at position $n$ is
\begin{equation}\label{e:tail}
 D_n(z)\big(\pi_z(\omega)+O(1/n)\big)
\end{equation}
for the remaining infinite word $\omega$, uniformly for $a\le
z\le b$. This follows by the product rule applied to
$z^n F_\omega(z)$, since each term differentiating $F_\omega$
at least once has relative factor $O(1/n)$. For large $n$ the
differences $u_i'-u_j'$ have absolute value at least $\theta/2$
throughout the chosen short interval.

Choose a genuine witness $(x_0,y_0)$ at this node. For any other
one $(x,y)$ at the node, apply the mean value theorem to
$u_1-u_2$ and use the common derivative at each endpoint.
By \eqref{e:tail},
\[
       |x-x_0|\lesssim D_n(x)+D_n(x_0)\lesssim n^s b^{n-s}.
\]
In particular $(n-s)|\log x-\log x_0|=o(1)$ uniformly, so
$D_n(x)/D_n(x_0)=1+o(1)$ and $|x-x_0|\lesssim D_n(x_0)$.
By the uniform Lipschitz estimate on the original prefixes and
their zeroth order tail bound, $|y-y_0|\lesssim n^s b^{n-s}$.
Thus the diameter in the original two coordinates is
$O(n^s b^{n-s})$, even when the equality used to find $x$ was
at positive derivative order.

Let $\mathbf u=(u_i)_i$ and let $\mathbf v$ denote the next $L$
letters in the $m$ rows of a child, read as a tuple of words.
Expand $\mathbf u(x)$ at $x_0$ and divide the common $s$-th
derivative equation by $D_n(x_0)$. For some real number $z_*$,
\begin{equation}\label{e:taylor}
 \pi_{x_0}(\mathbf v)=
 -\frac{\mathbf u(x_0)}{D_n(x_0)}
 +z_*\ind-\frac{x-x_0}{D_n(x_0)}\mathbf u'(x_0)
 +O(x_0^L)+o(1).
\end{equation}
Here $\pi$ acts row by row. To verify the errors, the Taylor
remainder divided by $D_n(x_0)$ is $O(D_n(x_0))$. In
\eqref{e:tail} replace $D_n(x)/D_n(x_0)$ by one and all the
infinite tail values at $x$ by those at $x_0$ at cost $o(1)$.
Only then truncate these tails to $L$ letters. This costs at
most $\sqrt m\max_{d\in A}|d|\, x_0^L/(1-b)$ in norm.
All $o(1)$ terms are uniform over the nodes and can be bounded
by $a^L$ after choosing the initial length. Consequently every
child has its next $L$ letters in the same tube, with centre and
direction determined by this node and its one chosen witness.
The direction belongs to the compact family used above. There
are at most $\exp(L(\log K+\eps))$ children.

Iterate at lengths $n,n+L,n+2L,\ldots$. The number of initial
nodes is finite, and the polynomial factor in the diameter bound
does not affect the upper box dimension. Successive covering
radii have bounded ratio. The upper box dimension on this piece
is therefore at most $(\log K+\eps)/\chi(b)$. Taking the
countable union proves the required packing estimate over good
parameters.

\subsection*{The discarded parameters}
For each $\xi>0$, cover $\hole$ by countably many sets of upper
box dimension at most $\xi$. Each such set needs at most
$b^{-2\xi n}$ intervals of length $b^n$ for large $n$.
Over one interval, $Z_1$ is covered using the $\ell^n$ length
$n$ prefixes. Their graphs have uniformly bounded derivatives,
and the tails have size $O(b^n)$. A bounded number of balls of
radius $b^n$ per prefix suffices. This gives packing dimension
at most $h/\chi(b)+2\xi$ over $\hole$. Let $\xi$ go to zero.
Since $K\ge\ell$ this completes \eqref{e:finite}. Projection
and then $\eps\downarrow0$ give the asserted consequences.
\end{proof}

\section{Accessible intersections and local lower bounds}\label{s:low}

In this section we allow arbitrary digits, including negative
ones. The good-parameter conclusion for any such alphabet follows
by translating one digit to zero, which leaves all differences
unchanged. Call a coincidence at $x$ simple if two distinct
addresses agree in value and differ in first derivative. Removing
a common prefix leaves the orders of zeros at positive parameters
unchanged.

\begin{lem}\label{l:derived}
The set $\calD$ is relatively closed. The parameters with a
simple coincidence are dense in $\calD'$ and belong to
$\calD'$. If some point has at least three addresses at $x$,
then $x\in\calD'$.
\end{lem}

\begin{proof}
The set $\calD$ consists exactly of parameters where two
addresses beginning with different digits coincide in value.
Closedness follows by compactness of this set of address pairs.
Write a normalized difference as
$F(t)=\sum_{i\ge0}d_i t^i$, $d_i\in A-A$, $d_0\ne0$. Suppose
$F$ has a zero at $x$ of order $k$. On either side of $x$ it has
a definite sign locally. If on some side there are arbitrarily
large indices $j$ at which $d_j$ can be changed in the direction
opposite to that sign, make one such change at a time. We get
$F_j(t)=F(t)+e_jt^j$ with $e_j$ in a fixed finite set of nonzero
numbers. Each is a valid difference. By the signs at $x$ and
at a fixed nearby point on the chosen side, we obtain roots
$t_j\ne x$ approaching $x$ on that side.

These roots are simple for large $j$. In fact, write
$F(t)=(t-x)^k H(t)$ with $H(x)\ne0$. If $b_1<1$ bounds the
nearby interval from above, $|t_j-x|=O(b_1^{j/k})$ and
\[
 (t_j-x)\frac{F_j'(t_j)}{F(t_j)}
   = k+(t_j-x)\frac{H'(t_j)}{H(t_j)}-j\frac{t_j-x}{t_j}
       \longrightarrow k .
\]
The perturbation is always possible for odd $k$. For even $k$
it can fail only at a positive contact whose coefficients are
eventually all $\min(A-A)$, or a negative contact with the
opposite extreme tail. In either case the two original addresses
eventually consist of opposite extreme digits. For three distinct
addresses this cannot hold for every pair. This proves the
three-address assertion and also puts all simple contacts in
$\calD'$.

Finally let $x_i\in\calD\setminus\{x\}$ tend to $x$. Choose
witness pairs after removing common prefixes, and pass to a
subsequence converging to a pair distinct in the first letter.
The limiting difference vanishes at $x$. If the perturbation
above is unavailable, consider for instance the case of positive
contact. The approximating pairs eventually agree with the
limiting pair through the start of the extreme tail. After that
the difference coefficients can only increase. Thus for large
$i$ the approximating difference at $x_i$ is at least
$F(x_i)>0$, a contradiction. Negative contact is identical
after changing signs.
\end{proof}

We give the lower bound construction explicitly. The periodic
anchor and the use of separated long blocks follow the argument
of Simon and Xiao \cite[Theorem~1.7 and Section~4.1]{SX}. Here
we start with a single simple intersection, select which branch
to repeat using the observable, and find a good parameter
\emph{inside} the resulting family before choosing the long
blocks.

\begin{lem}\label{l:tails}
Let $u$ be a fixed finite word, $J=[a_1,b_1]\subset I_A$,
and $f$ a $C^1$ function near $J$. Suppose that for every
$\omega\in A^{\N_0}$ the function
\[
                       f(t)-F_{u\omega}(t)
\]
has a unique zero $x(\omega)$ in the interior of $J$, with
nonzero derivative there. Then
\[
           \hd\{x(\omega):\omega\in A^{\N_0}\}
                       \ge h/\chi(a_1).
\]
\end{lem}

\begin{proof}
We first note a separation estimate. Suppose a subfamily has a
fixed additional prefix of length $q$ followed by arbitrary
concatenations of $N\ge2$ blocks of length $L$. Assume the
images of the convex hull of $K_t$ by these blocks have a
uniform positive pairwise gap on the smaller compact interval
containing all the roots under consideration. If two block
sequences agree for $k$ blocks and then differ, evaluate both
functions at the root of the first. The difference has magnitude
at least $c a_1^{|u|+q+kL}$ by the gap. All derivatives are
bounded above in absolute value uniformly on $J$. The mean
value theorem therefore separates the two roots by at least
$c' a_1^{kL}$, with constants allowed to depend on the fixed
prefix and blocks. The root map is continuous by compactness and
uniqueness. The pushforward of uniform independent block choices
has mass $O(r^{\log N/(L\chi(a_1))})$ on balls of radius $r$,
by the separation at consecutive block levels.

First allow just the two extreme digits as single-letter blocks.
Their intervals are separated uniformly on $J$ because $b_1<1/2$.
The root set already has positive Hausdorff dimension. Choose
one such root $x_0$ outside the packing-null set of
Lemma~\ref{l:generic} for the whole alphabet and $J$. By the end
of Section~\ref{s:lift}, for any $0<\eta<h$ we can find length
$L$ blocks with $N\ge\exp(L(h-\eta))$ which remain separated
near $x_0$. Take a closed neighbourhood there, and fix a
sufficiently long additional prefix of the address realizing
$x_0$ to keep all subsequent roots in that neighbourhood, by
continuity. Now concatenate the chosen blocks. The estimate of
the preceding paragraph and the mass distribution principle
give dimension at least $(h-\eta)/\chi(a_1)$. Send $\eta$ to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:local}]
Fix $(x,y)\in U\cap\Gamma$. We can find a simple coincidence
arbitrarily close to this pair. Indeed, fix a sufficiently long
prefix of an address of $y$ at $x$. Use Lemma~\ref{l:derived}
to find a nearby parameter with a simple coincidence, and
prepend the fixed prefix to both addresses. Their common value
is then close to $y$. Their derivative difference at the
coincidence is multiplied by a positive power of the parameter.
Write the resulting two branches as $F_\alpha,F_\beta$, meeting
at $x_1$. This new pair lies in $U\cap\Gamma$.

The vectors $(1,F_\alpha'(x_1))$ and $(1,F_\beta'(x_1))$ are
independent. After interchanging the addresses if necessary,
$G(t,F_\alpha(t))$ has nonzero derivative at $x_1$. Choose a
small closed interval $J=[a_1,b_1]$ about $x_1$ on which the
two graphs lie in $U$, the difference has opposite signs at
the ends and derivative bounded away from zero, and the
derivative along the chosen graph of $G$ stays away from zero.
Repeat a long prefix of $\alpha$ periodically to give an
address $\alpha_*$ and set $f=F_{\alpha_*}$. Fix a long prefix
$u$ of $\beta$. These choices can ensure the same conditions on
$J$ for $f$ and every $F_{u\omega}$, since long prefixes give
uniform $C^1$ approximation. In addition take both prefixes
past the first disagreement. The map $t\mapsto G(t,f(t))$
is bi-Lipschitz on $J$.

At every resulting root $t$, the point $f(t)$ has infinitely
many addresses. One can use any number of repetitions of the
period of $\alpha_*$ and then take $u\omega$, since the period
map fixes $f(t)$. These addresses are distinct by the first
disagreement within that period. Lemma~\ref{l:tails} gives
\eqref{e:low} by allowing $a_1$ to approach $x$. It also proves
density of $Z_\infty$ in $\Gamma$. Conversely, $\Gamma$ is
relatively closed by compactness of address space, and contains
$Z_3$ by Lemma~\ref{l:derived}.

If $K=\ell$, Theorem~\ref{t:finite} bounds the packing dimension
of the graph on $U$ by $s(U)$. Indeed one may cover by
countably many compact parameter intervals on each of which
the supremum of $\sA$ exceeds $s(U)$ by at most a prescribed
positive tolerance. The images satisfy the same upper bound by
local Lipschitz continuity. The same argument applies to
$T_{\rm u}$ on $J$ since $T_{\rm u}\subset\calD'$. The lower
bound for parameters uses $G(t,y)=t$.

For completeness, if $E,F$ are finite real sets of sizes
$r,s\ge2$, then $|E+F|\ge r+s-1$, with equality only for
arithmetic progressions with common step. Indeed, in the
increasingly ordered addition table every monotone path from
the smallest to the largest corner with unit horizontal or
vertical steps visits $r+s-1$ distinct values. Under equality
every path visits the same values in the same order. Interchange
the steps around each elementary square to see that all successive
increments coincide. Thus for $\ell\le4$ a rectangle of size
greater than $\ell$ in \eqref{e:cap} would require
$r+s-1=\ell$ and make $A$ an arithmetic progression. In that
case the first-level hull intervals are disjoint on $I_A$,
so $\calD$ is empty. This proves all assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:sx}]
For $A=\{0,1,3\}$, $A-A$ consists of all integers from $-3$
through $3$. Thus $K_x-K_x=[-3/(1-x),3/(1-x)]$ for
$x\ge1/7$, since its first-level intervals cover this hull.
For every $x\ge1/4$ in $I_A$, $1\in x(K_x-K_x)$, and the
first two pieces meet. For $x<1/4$ the first-level hulls are
disjoint. Hence $\calD=\calD'=[1/4,1/3)$ relative to $I_A$.
Apply the lower bounds of Theorem~\ref{t:local} on the open
strip $(a,b)\times\R$ and Theorem~\ref{t:finite} on its closure.
Since $h/\chi(b)<1$, $T_{\rm u}$ is null on a countable cover
of $(1/4,1/3)$, giving the uniform assertion for almost every
parameter.
\end{proof}

\section{A sharp five-digit example for the joint set}\label{s:five}

Fix an integer $M\ge10$. Let
\[
 E=\{0,1\},\qquad F=\{-M,0,1\},\qquad
 A=E+F=\{-M,1-M,0,1,2\},\qquad x_*=1/M.
\]
Both $E$ and $F$ lie in $A$, so $K(A)\ge6$.
A larger product in \eqref{e:cap}, with the two sizes summing
to at most six, would require sizes $2,4$ or $3,3$ up to
interchange. Equality in the sumset estimate just proved would
make $A$ an arithmetic progression. Thus $K(A)=6$.

\begin{prop}\label{p:five}
For this alphabet both dimensions of the joint set have the
same right local limit,
\[
 \lim_{\delta\downarrow0}
 \hd\big(Z_\infty\cap((x_*,x_*+\delta)\times\R)\big)
 =
 \lim_{\delta\downarrow0}
 \pd\big(Z_\infty\cap((x_*,x_*+\delta)\times\R)\big)
 =\frac{\log6}{\log M}.
\]
\end{prop}

\begin{proof}
The upper bound follows from Theorem~\ref{t:finite}. For the
reverse bound fix a sufficiently small $\delta>0$. Choose a
large integer $j\ge2$ and look for roots of
\begin{equation}\label{e:example}
            1-Mt+t^j(1+t^2 F_\omega(t))=0,
              \qquad \omega\in F^{\N_0}.
\end{equation}
The parentheses are uniformly positive on $J=[x_*,x_*+\delta]$,
since $Mt^2/(1-t)<1$ there. The functions in
\eqref{e:example} are positive at $x_*$ and negative at the
right endpoint for large $j$. Their derivatives tend uniformly
to $-M$. They are address functions for $F$ with the same
fixed prefix. Lemma~\ref{l:tails} applied with alphabet $F$
and $f=0$ gives a compact set of roots of Hausdorff dimension
at least $\log3/\log M$. This step avoids asking for separation
of the $F$-words at $x_*$, where there is an exact overlap.

At each root $t$, every word on $E$ gives an infinitely coded
value for $A$. Indeed, add the nontrivial $F$-word of value zero
from \eqref{e:example} to the $E$-word after padding the former
by any number of initial zeros. All resulting $A$-words are
distinct. Use a measure on the roots with ball bound $C r^s$,
$s<\log3/\log M$, from the separated-block construction. Take
an independent fair $E$-word and map the pair to its parameter
and value. For every fixed root the second coordinate has a
uniform ball bound $C' r^{\log2/\log M}$ by the gap between
the two $E$-intervals and $t\ge x_*$. A ball in the plane thus
has mass at most $C C' r^{s+\log2/\log M}$. Taking $s$ up to
$\log3/\log M$ proves the claim.
\end{proof}

The example separates the size of the joint set from the
single-word exponent. The extra binary choices are vertical.
It remains natural to ask whether the parameter projection
always satisfies $\pd(T_{\rm u}\cap[a,b])\le h/\chi(b)$, even
when $K(A)>\ell$.

\medskip
\noindent{\small\textbf{Formal verification.}
The \href{https://github.com/AxelHu/lean-formalizations/tree/33a96d284e428f49f594db49f493927bd06a1151/delayed-slices}{Lean proofs} and
\href{https://github.com/AxelHu/lean-formalizations/blob/33a96d284e428f49f594db49f493927bd06a1151/delayed-slices/Lean/DelayedSlicesStatement.lean}{formal statements} give the upper estimates
and the almost-everywhere bound conditional on the projection
moment comparison in Section~5. The comparison itself, the lower
bounds and the five-digit example are proved on paper.}\par

\end{document}